\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks,allcolors=sea,pdfauthor={Zhongpai Gao},pdftitle={Short Factors and the Zeros of Hecke L-Functions}]{hyperref}
\newtheorem{main}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\NN}{\mathrm N}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\bbI}{\mathfrak b}
\newcommand{\pp}{\mathfrak p}
\newcommand{\rr}{\mathfrak r}
\newcommand{\nn}{\mathfrak n}
\newcommand{\even}{\mathcal E}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ars}{\operatorname{arsinh}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\one}{\mathbf1}
\title{\bfseries Short Factors and the Zeros of Hecke \(L\)-Functions}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How far to the right can the zeros of a Hecke \(L\)-function lie?
We show how to read the answer from the negative values of a finite
sum. The sum runs over products of two ideals of combined norm near
\(X\). In a real quadratic field, one factor need only have norm at
most a constant times \((\log X)^2\). The other is a product of an
even number of distinct prime ideals and can have norm as large as
a constant times \(X\).

For each fixed unitary Hecke character, the growth exponent of the
negative part of the sum equals the supremum of the real parts of the
nontrivial zeros. It suffices to test \(X=\exp(\sqrt{\pi n})\) for
positive integers \(n\). If all the zeros in the strip lie on the
critical line, we determine the exact lower limit of the sum divided
by \(\sqrt X\). In degree \(d\), a suitable window gives a cutoff of
order \((\log X)^d\). We account explicitly for the pole of a pure
norm twist. For \(\QQ(\sqrt2)\) we also give a test using pairs of
split primes and the signs of integer traces.
\end{abstract}

\section{What the short factor measures}
Start with an ideal \(\nn\). Write it as \(\aaI\bbI\) in all ways
for which \(\aaI\) is a product of two, four, or more distinct prime
ideals, always an even number. Add up \(\log\NN\bbI\) over these
choices. A prime ideal contributes nothing. A product of three
distinct primes contributes the logarithm of its norm, since each
prime takes a turn as \(\bbI\).

Multiply this total by the character value of \(\nn\) and sum over
ideals of norm near \(X\). How negative can the real part become?
After averaging, we can discard large values of \(\NN\bbI\) and
still recover a weighted prime sum to within \(o(\sqrt X)\).
Theorem~\ref{main} shows that a lower bound of order \(-\sqrt X\)
for the resulting sum is equivalent to the Riemann hypothesis
for the chosen character.

Here is the simplest version of the result. Fix a real quadratic field
\(K\) and a unitary Hecke character \(\chi\) other than a power
\(\NN^{it}\) of the absolute norm. All ideals in sums are nonzero
integral ideals. Set \(\chi=0\) on ideals meeting its finite conductor.
Write \(a=\NN\aaI,\ b=\NN\bbI\), and let \(\even\) be the set of
squarefree \(\aaI\) with a positive even number of prime ideal factors.
Two conjugate primes count separately. Fix \(h>0\) and put
\begin{equation}\label{window}
 g(u)=\int_0^h e^v\one_{(0,h)}(u+v)\dd v,\qquad
 g_t(u)=\sqrt{\frac{t}{2\pi}}\int_{\RR}e^{-tv^2/2}g(u-v)\dd v .
\end{equation}
We take \(t=\log X\). Thus the standard deviation in the second average
is \(1/\sqrt{\log X}\). The width of the original window stays fixed.

For constants \(C,D>1\) chosen as in Lemma~\ref{short} with \(A=1\), define
\begin{equation}\label{finite}
 \mathcal D(X)=2\re
 \sum_{\substack{\aaI\in\even\\ X/(Ct^2)<a\le DX}}\chi(\aaI)
 \sum_{2\le b\le CDt^2}\chi(\bbI)\log b\,g_t(\log(ab/X)).
\end{equation}
The inner sum runs over ideals, including distinct ideals of the same
norm. Both ranges use the same \(C\).

Write \(F(s)=L_K(s,\chi)\), with the Euler factors at the conductor
omitted. Let \(\rho\) run over its zeros in \(0<\re s<1\), with
multiplicities, and put \(\beta=\sup_\rho\re\rho\).
For real \(y\) write \(y_-=\max(0,-y)\).

\begin{main}\label{main}
Fix $K,\chi,h$ and choose $C,D$ once for this data.
For every \(1/2\le\sigma<1\), the following conditions are equivalent.
\begin{enumerate}
\item \(F\) has no zeros in \(\re s>\sigma\).
\item \(\mathcal D(X)\ge -C_\sigma X^\sigma\) for some constant \(C_\sigma\) and all large real \(X\).
\end{enumerate}
Moreover,
\begin{align}
 \limsup_{X\to\infty}\frac{\log(1+\mathcal D(X)_-)}{\log X}
     &=\beta,\label{exp}\\
 \liminf_{X\to\infty}\frac{\mathcal D(X)}{\sqrt X}
     &=-\sum_\rho\left|\frac{e^{h\rho}-1}{\rho}\right|^2
       \qquad\text{if }\beta=\tfrac12.\label{edge}
\end{align}
The series in \eqref{edge} converges and is strictly positive before
the minus sign. If \(\beta>1/2\), the lower limit is \(-\infty\).
\end{main}

Only the real part is needed even when the coefficients of \(F\) are
complex. The assertion concerns all heights for a fixed character.
The gain is in the length of the inner sum. Bounding the negative
part still requires proving condition 2, which is as strong as
condition 1. Constants may depend on the character, including its
conductor. We make no claim that the cutoff is optimal.

\paragraph{Why two different lengths appear.}
Möbius inversion recovers the prime weights. Keeping only even counts produces
an extra squarefree sum. We first show that the latter, after subtracting
any pole, is \(o(\sqrt X)\). The functional equation then makes the
sum over \(\bbI\) very small when its natural scale \(X/a\) exceeds
\(C(\log X)^2\). This step needs the \emph{whole} inner sum. Cutting
it off first can destroy the cancellation.

\paragraph{Relation to earlier work.}
The use of a one-sided prime sum to exclude zeros goes back to Landau.
Rubinstein \cite{Rub} explains this step for a weighted prime-power
sum, and Adriazola \cite{Adr} studies one shift and a sampling condition.
B\'aez-Duarte \cite{BD} treats Möbius convolutions for the zeta function.
Gupta and Vatwani \cite{GV} give criteria of Riesz type in the Selberg
class. Our question concerns the length of an ideal factor in a
finite sum with an even-parity restriction. An additional issue is that
the Gaussian changes with \(X\). We prove the converse at the single
choice \(t=\log X\), without assuming bounds at several smoothing
scales for the same \(X\). Danesh \cite{Dan} treats narrowing intervals
in a two-function test for zeta. Park \cite[Theorem 4.3]{Park}
obtains an exact negative-part exponent for a Gaussian-smoothed Farey
expression on a sparse sequence. Section~\ref{sampling} adapts his
quadrature idea to a Gaussian whose variance decreases with the scale.

For the example in Section~\ref{pell}, compare the distribution of
prime ideals in real quadratic fields studied by Baier and Roy \cite{BR}.
We pair split primes by rank and track the sign of an integer. The
exact weight requires no common zero-free region for higher powers.
A cubic approximation uses a separate hypothesis, stated explicitly
there. Neither description supplies the missing cancellation.

\paragraph{Reading guide.}
Sections 2--5 prove the result. Section 6 reduces the number of
scales to test. Section 7 works before Gaussian averaging.
For a concrete example with ordinary primes and integer signs,
one can go directly to Section~\ref{pell}.

\clearpage
\section{The general formula and its main terms}\label{general}
Let \(K\) now be any number field of degree \(d\). Work with the
primitive character at its conductor. Write \(m=\lceil d/2\rceil\),
\(w=g^{*m}\) for the \(m\)-fold convolution on \(\RR\), and
\(w_t=w*k_t\), where \(k_t\) is the centered Gaussian density of
variance \(1/t\). Its transform is
\begin{equation}\label{M}
 M_t(s)=\int_{\RR}w_t(u)e^{su}\dd u
 =G(s)^m e^{s^2/(2t)},\qquad
 G(s)=\frac{(e^{hs}-1)(e^{h(1-s)}-1)}{s(1-s)} .
\end{equation}
Use continuity at \(0,1\). We write \(M_\infty=G^m,\ w_\infty=w\).
Integrating first in \(u+v\) proves \eqref{M}. The transform has no
zeros in the open strip, and \(G(1/2+iy)>0\).

Put \(\mathcal E_0=\even\cup\{(1)\}\). Define
\begin{align*}
 P_t(X)&=\sum_{\nn}\Lambda_K(\nn)\chi(\nn)w_t(\log(\NN\nn/X)),\\
 U_t(Y)&=\sum_{\bbI}\chi(\bbI)\log b\,w_t(\log(b/Y)),\\
 Q_t(X)&=\sum_{\aaI}\mu_K^2(\aaI)\chi(\aaI)U_t(X/a).
\end{align*}
Here \(\Lambda_K(\pp^j)=\log\NN\pp\) for \(j\ge1\), with value zero
elsewhere, and \(\mu_K\) is the ideal Möbius function. Absolute
convergence follows from compact support or Gaussian decay.
The coefficient identity
\(\mu_K=2\one_{\mathcal E_0}-\mu_K^2\) and
\(\mu_K*\log\NN=\Lambda_K\) give
\begin{equation}\label{parity}
 P_t(X)=2\sum_{\aaI\in\mathcal E_0}\chi(\aaI)U_t(X/a)-Q_t(X).
\end{equation}

There are three possible pole terms. They are all zero unless
\(\chi=\NN^{i\theta}\). In that case let \(s_0=1+i\theta\) and
\(F_2(s)=L_K(s,\chi^2)\), using the same omitted primes as for \(F\).
Define
\begin{equation}\label{polar}
 R_{J,t}(Y)=\Res_{s=s_0} M_t(s)Y^s A_J(s),\qquad
 A_P=-F'/F,\quad A_U=-F',\quad A_Q=-FF'/F_2(2s).
\end{equation}
These quantities involve only the Laurent coefficients at the known
pole and values in absolute convergence. In particular
\(R_{P,t}(Y)=M_t(s_0)Y^{s_0}\).
More explicitly, write \(F(s)=r/(s-s_0)+c_0+O(s-s_0)\),
\(J(s)=M_t(s)Y^s\), and \(I(s)=J(s)/F_2(2s)\). Then
\[
 R_{U,t}(Y)=rJ'(s_0),\qquad
 R_{Q,t}(Y)=\tfrac12 r^2 I''(s_0)+r c_0 I'(s_0).
\]
Indeed \(-FF'=-(F^2)'/2\) has no simple pole term.
The next formula includes the pole terms from the removed rows.

\begin{main}\label{generalmain}
In \eqref{finite} replace \(t^2\) by \(t^d\) in both places and \(g_t\)
by \(w_t\). Denote the resulting sum by \(D_0(X)\). Set
\begin{equation}\label{correct}
 \mathcal D(X)=D_0(X)+\re\!\left(
 2\!\!\sum_{\substack{\aaI\in\mathcal E_0\\a\le X/(Ct^d)}}\!\!
 \chi(\aaI)R_{U,t}(X/a)-R_{Q,t}(X)-R_{P,t}(X)\right).
\end{equation}
Then
\begin{equation}\label{target}
 \mathcal D(X)=\re(P_t(X)-R_{P,t}(X))+o(\sqrt X),\qquad t=\log X .
\end{equation}
The conclusions of Theorem~\ref{main} hold with \(|(e^{h\rho}-1)/\rho|^{2m}\) in
\eqref{edge}. In particular it covers all infinite-order unitary
characters of real quadratic fields, including norm twists.
\end{main}

For a character of infinite order modulo norm powers one can set
every \(R\) to zero. The proof uses ordinary analytic properties of
Hecke \(L\)-functions \cite{Hecke,IK}. We recall the estimates as they
are needed. In particular, for fixed data \(F\) is meromorphic with
only the possible simple pole above, is nonvanishing on \(\re s=1\),
and has \(O(\log(2+|v|))\) nontrivial zeros of height in \([v,v+1]\).
The completed function has degree \(d\) and satisfies the functional
equation with the conjugate character. Thus the zeros for \(F\)
are symmetric under \(\rho\mapsto1-\bar\rho\).

\section{Removing the squarefree term}
The little-oh in the next lemma matters for the exact lower limit.
An absolute bound of order \(\sqrt X\) would suffice for detecting
zeros to the right of the line.

\begin{lemma}\label{square}
For the original window and uniformly for \(1\le t<\infty\),
\(Q_t(X)-R_{Q,t}(X)=o(\sqrt X)\).
\end{lemma}
\begin{proof}
First set \(t=\infty\). Define
\[
 W(Y)=-\frac1{2\pi i}\int_{\re s=2}M_\infty(s)F(s)F'(s)Y^s\dd s.
\]
Write \(R_W\) for its residue at \(s_0\), or zero in
the entire case. Expanding the squarefree condition gives
\begin{equation}\label{rconv}
 Q_\infty(X)-R_{Q,\infty}(X)=
 \sum_{\rr}\mu_K(\rr)\chi^2(\rr)V(X/r^2),
 \quad V=W-R_W,\quad r=\NN\rr .
\end{equation}
Indeed \(\mu_K^2(\aaI)=\sum_{\rr^2\mid\aaI}\mu_K(\rr)\), and the
series for \(1/F_2(2s)\) converges absolutely in a neighborhood of
\(s_0\). This also justifies differentiating there.

We claim that
\begin{equation}\label{V}
 V(Y)\ll
 \begin{cases}
 Y^{2/5}&(Y\ge1),\\
 Y(1+|\log Y|^2)&(0<Y\le1).
 \end{cases}
\end{equation}
For small \(Y\), \(W\) vanishes below \(e^{-mh}\) and the pole has
order at most three. For large \(Y\) move to \(\re s=2/5\).
In a fixed strip \(M_\infty(s)\ll(1+|\Im s|)^{-2m}\).
Convexity and Cauchy's estimate give
\(F,F'\ll_\eps (1+|\Im s|)^{3d/10+\eps}\)
on this line. This proves absolute integrability when \(d=1\) or
\(d\ge3\), since \(2m>1+3d/5\).

For \(d=2\) we give the extra mean-square argument. On \(\re s=3/5\)
and \(T\le|\Im s|\le2T\), approximate \(F\) by its series with the
factor \(e^{-n/V_0}\), \(V_0=T^{3/2}\). In the integral with
\(\Gamma(z)V_0^zF(s+z)\), move from \(\re z=2\) to
\(-3/5-\delta\), \(0<\delta<1/10\).
The residue at zero is \(F(s)\). A pole at \(s+z=s_0\) contributes
exponentially little for large \(T\). The functional equation on the
new line and exponential decay of \(\Gamma\) give error
\(O_\delta(V_0^{-3/5-\delta}T^{1+2\delta})\).
Differentiation costs at most logarithmic factors, by the same
functional equation and absolute convergence on the reflected line.
Cut at \(V_0\log^2 T\) with negligible error. The coefficients before
\(n^{-s}\) are bounded by the divisor function times \(1+\log n\).
Their squares weighted by \(n^{-6/5}\) are summable. The mean-value
theorem for Dirichlet polynomials \cite{MV} gives a square integral
\(O_\eps(T^{3/2+\eps})\) for both functions, including the errors.
Reflecting to \(2/5\) costs \(T^{2/5}\) in the squared norm, up to
logarithms. Thus on each dyadic segment the integral of \(|FF'|\)
is \(O_\eps(T^{19/10+\eps})\), enough against \(T^{-2}\).
The horizontal edges in these shifts tend to zero by convexity.
This proves \eqref{V}.

The number of ideals of norm at most \(Z\) is \(O_K(Z)\). Also
\begin{equation}\label{mu}
 \sum_{r\le Z}\mu_K(\rr)\chi^2(\rr)=o(Z).
\end{equation}
For clarity, apply Wiener--Ikehara \cite{Kor} to
\(\zeta_K(s)+B(s)\), with \(B\) the Dirichlet series of the real
or imaginary parts of these coefficients. Each sum has nonnegative
coefficients. The two choices of \(B\) are linear combinations of
\(1/F_2(s)\) and its conjugate reflection across the real axis.
They are holomorphic along \(\re s=1\), including at a possible
pole of \(F_2\). Omitted local factors cause no problem there.
Subtract the ideal counting asymptotic to get \eqref{mu}.

Set \(Z=\sqrt X\). In \eqref{rconv} the ranges \(r<\eta Z\)
and \(r>MZ\) cost \(O(Z\eta^{1/5})\) and
\(O(Z(1+\log^2 M)/M)\), respectively, by dyadic summation.
On the remaining compact interval in \(r/Z\), approximate
\(V((r/Z)^{-2})\) uniformly by step functions. Continuity follows
from the locally finite sum for \(W\). Now \eqref{mu} proves the claim
for \(t=\infty\).
Finally average this identity at \(Xe^u\) against \(k_t(u)\).
Residues commute with this integration. The normalized error is bounded
for all \(X>0\) by the same estimates, and
\(\int_{|u|>A}e^{u/2}k_t(u)\dd u\) tends to zero uniformly for \(t\ge1\)
as \(A\to\infty\). This proves the uniform assertion.
\end{proof}

\section{Why one factor can be short}
\begin{lemma}\label{short}
Fix \(A>0\). For \(t/2\le\log X\le 2t\), \(t\) large, one can choose
\(C\), then \(D\), depending only on \(A,K,\chi,h\), so that
\begin{align}
 \sum_{\aaI\in\mathcal E_0}\chi(\aaI)U_t(X/a)
  &=
 \sum_{\substack{\aaI\in\mathcal E_0\\a\le X/(Ct^d)}}
 \chi(\aaI)R_{U,t}(X/a) \notag\\[-2pt]
 &\quad+
 \sum_{\substack{\aaI\in\even\\X/(Ct^d)<a\le DX}}\chi(\aaI)
 \sum_{2\le b\le CDt^d}\chi(\bbI)\log b\,w_t(\log(ab/X))
 +O(X^{-A}).\label{trunc}
\end{align}
\end{lemma}
\begin{proof}
Take \(j=\lceil t\rceil\). In the Mellin integral for \(U_t(Y)\)
move from \(2\) to \(-j\), subtracting \(R_{U,t}(Y)\).
For constants \(B_0,B_1\) depending only on the fixed character
and field, we have
\begin{equation}\label{gamma}
 |F'(-j+iv)|\le [B_0(j+|v|)]^{dj+B_1}.
\end{equation}
To see this, write the gamma factors as \(d\) real gamma factors
\(\Gamma_{\RR}(s+\mu)=\pi^{-(s+\mu)/2}\Gamma((s+\mu)/2)\),
splitting each complex factor by duplication.
On reflection, each ratio has the form
\(\Gamma_{\RR}(1-s+\bar\mu)/\Gamma_{\RR}(s+\mu)\).
Reflect the denominator by the sine formula. Stirling's bound in
the right half-plane gives a power \(j+O_\mu(1)\) of \(j+|v|\)
times at most a constant to the power \(j\). Indeed the two
gamma factors supply exponential decay in \(|v|\) canceling
the sine growth, up to \(e^{O_\mu(j)}\), since
\(y\arctan(x/y)\le x\) for \(x,y>0\).
The reflected series converges absolutely. The estimate holds on
a circle of fixed small radius with an adjusted constant in the
exponent, so Cauchy's formula gives \eqref{gamma}.

Compact support gives \(|G(-j+iv)|^m\ll e^{mhj}\). The other
factor in \eqref{M} has modulus \(e^{(j^2-v^2)/(2t)}\).
Putting \(v=tu\) gives constants \(B_2,B_3\) such that
\begin{equation}\label{tail}
 |U_t(Y)-R_{U,t}(Y)|\ll t^{B_2}(B_3t^d/Y)^j.
\end{equation}
Indeed \((2+|u|)^{dj+B_1}e^{-tu^2/4}\) has supremum at most
a constant to the power \(j\), and the remaining Gaussian is integrable.
Choose \(C\) with \(\log(C/B_3)>2(A+3)\).
For \(a\le X/(Ct^d)\) this makes the error \(O(X^{-A-2})\) per
ideal. We can now discard these complete rows after accounting for
their pole terms.

For all other rows, any pair discarded in \eqref{trunc} has
\(ab>DX\). Choose \(D=e^{mh+B}\). In
\(j'\le\log(ab/X)-\log D<j'+1\), \(j'\ge0\) integral, the window
is \(O(\sqrt t\,e^{-t(B+j')^2/2})\).
The sum of \(\log b\) over the pairs is
\(O(DXe^{j'}(1+\log(DX)+j')^2)\) by ideal counting.
Taking \(B^2/2>2(A+3)\) makes the tail \(O(X^{-A})\).
The unit outer ideal has already been removed, and \(b=1\)
contributes zero.
\end{proof}

Combining \eqref{parity}, Lemma~\ref{square} and Lemma~\ref{short}
with \(A=1\) proves \eqref{target}. The freedom to choose \(A\)
applies to \eqref{trunc} alone. The squarefree term has its own error.

\section{Detecting zeros at a single smoothing scale}\label{detect}
There is a subtlety in using \eqref{target}. A Mellin transform
at fixed \(t\) does not directly apply when \(t=\log X\). We give
the continuation argument because a pointwise replacement of the
moving Gaussian by its limit could hide a zero.

Put \(u=\log X\ge1\) and \(B(u)=\re(P_u(e^u)-R_{P,u}(e^u))\).
The explicit formula gives
\begin{equation}\label{EF}
 B(u)=-\re\sum_\rho G(\rho)^m e^{\rho u+\rho^2/(2u)}+O(1).
\end{equation}
Indeed, shift the integral of \((-F'/F)(s)M_u(s)e^{su}\)
from \(2\) to \(-1/2\). On the latter line the functional equation
bounds the logarithmic derivative by \(O(\log(2+|\Im s|))\) at
large heights. If a trivial zero lies on the line, change it to
a nearby fixed negative abscissa. The finitely many trivial zeros
crossed contribute \(O(1)\). For the horizontal edges take heights
tending to either infinity at distance \(\gg 1/\log(2+|v|)\)
from zero ordinates. The local partial fraction formula for the
logarithmic derivative gives \(O(\log^2(2+|v|))\) there
\cite[Chapter 5]{IK}. This uses the unit-interval count recalled
above. These bounds also prove the same formula for \(P_\infty(e^u)\)
with the Gaussian factor omitted. All zero sums here converge
absolutely since \(\sum_\rho|G(\rho)|^m<\infty\).
In particular \(B(u)=O(e^{\beta u})\).

\begin{lemma}\label{singular}
If \(B(u)\ge -O(e^{\sigma u})\), \(1/2\le\sigma<1\), then \(F\)
has no zeros of real part greater than \(\sigma\).
\end{lemma}
\begin{proof}
For \(\re z>1\) transform \eqref{EF} against \(e^{-zu}\) on
\([1,\infty)\). The bounded remainder gives a holomorphic term
in \(\re z>0\). To take the real part, put half weight on the zeros
of \(F\) and half on their conjugates, adding weights at coincidences.
Write \(b_\rho>0\) for the resulting multiplicities. The remaining
terms are
\[
 -b_\rho G(\rho)^m J_\rho(z),\qquad
 J_\rho(z)=\int_1^\infty e^{-(z-\rho)u+\rho^2/(2u)}\dd u.
\]
We explain two properties of their continuation.

First, on any bounded disk in \(\re z>0\) all terms with sufficiently
large \(|\Im\rho|\) form a holomorphic sum. Replace the ray of
integration by \(u=1+v e^{i\theta}\), \(v\ge0\), where
\(\theta=\operatorname{sgn}(\Im\rho)\pi/4\).
For \(\rho=\beta+i\gamma\), uniformly on a bounded rectangle
containing the disk and meeting \(\re z>1\),
\[
 \re((z-\rho)e^{i\theta})=|\gamma|/\sqrt2+O(1),\qquad
 \re(\rho^2/u)\le
 \frac{(1-\gamma^2+2|\gamma|)\re u}{|u|^2}.
\]
The second inequality uses \(|\Im u|\le\re u\). Thus the integrand
is \(O(\exp(-v|\gamma|/2))\) for sufficiently large \(|\gamma|\).
First deform on \(\re z>1\), where the joining arcs vanish, then
use the rotated integrals on the rectangle. The resulting series
converges normally there since \eqref{M} gives \(G(\rho)=O(|\gamma|^{-2})\)
and the number of zeros per unit interval, counting multiplicities,
is \(O(\log(2+|\gamma|))\). In particular, the height at which to
start the tail can be chosen once for the whole disk.

Second, each of the remaining integrals continues on a slit plane. After writing
\(u=1+ve^{i\theta}\), choose \(-\pi<\theta<\pi\) with
\(\re((z-\rho)e^{i\theta})>0\). Successive small rotations
continue the original integral on the plane slit horizontally
to the left of \(\rho\). In particular, it continues through a
neighborhood of any point on the real axis if \(\Im\rho\ne0\).
Approaching \(\rho\) from the right gives
\begin{equation}\label{simple}
 \lim_{\delta\downarrow0}\delta J_\rho(\rho+\delta)=1
\end{equation}
by the substitution \(v=\delta u\) and dominated convergence.
We only need continuation off these slits and the limit
\eqref{simple}, not meromorphicity at their endpoints.

Choose \(C_0\) so that \(B(u)+C_0 e^{\sigma u}\ge0\) on the
whole half-line. If its Laplace abscissa \(\alpha\) exceeded
\(\sigma\), the transform would have a real singularity at
\(\alpha\) by Landau's theorem. For completeness, analyticity in
a neighborhood there would let the Taylor series from a point
just to the right reach a real point to the left. Expanding in
the direction of decreasing real part gives nonnegative
integrated terms. Monotone convergence would force convergence
of the integral at this new point.

There can be no real zero to the right of \(\alpha\). Otherwise
approach the rightmost such zero along the real axis, contradicting
holomorphy there by \eqref{simple}. There are only finitely many
real zeros. Thus a singularity at \(\alpha\) must come from a
real zero there. Multiplying the transform by \(z-\alpha\) and
approaching from the right gives \(-b_\alpha G(\alpha)^m<0\),
impossible for a nonnegative integrand. Consequently the transform
is holomorphic on \(\re z>\sigma\).

Finally, if a zero lay in this half-plane, choose the rightmost
one at its height among the zeros and their conjugates. The
horizontal approach from the right encounters no other slit.
The other terms are analytic near that point. The nonzero limit
\(-b_\rho G(\rho)^m\) after multiplication by \(z-\rho\)
contradicts holomorphy. This last step also explains why taking
the real part cannot erase a zero.
\end{proof}

\paragraph{Proof of the two theorems.}
Equation \eqref{target}, the upper bound after \eqref{EF} and
Lemma~\ref{singular} give the equivalence, as well as \eqref{exp}
when \(\beta>1/2\). In that case a finite lower limit in
\eqref{edge} would contradict the equivalence at \(1/2\).
If \(\beta=1/2\), put \(\rho=1/2+i\gamma\).
Dominated convergence in the absolutely convergent sum gives
\begin{equation}\label{profile}
 e^{-u/2}\mathcal D(e^u)
 =-\sum_\rho G(\rho)^m\cos(\gamma u)+o(1).
\end{equation}
All coefficients before the minus sign are positive.
For any finite list of ordinates there are arbitrarily large
positive integers \(u\) with every \(\gamma u/(2\pi)\) arbitrarily
close to an integer, by simultaneous approximation. If the
approximants stay bounded, an exact common period and its multiples
suffice. The remaining coefficients have arbitrarily small sum.
This proves \eqref{edge}, including multiplicities. Nontrivial zeros
exist by the Hecke zero-counting formula, so the same subsequence
gives \eqref{exp} on the line. \hfill\(\square\)

\section{How many scales need to be tested?}\label{sampling}

The sum \(\mathcal D(X)\) can change abruptly when an ideal crosses
a cutoff. We can nevertheless test it on a discrete sequence. We
sample the smooth zero sum in \eqref{EF} and transfer back only
at the chosen points. This follows Park's method of comparing
a quadrature sum to a Laplace transform \cite[Lemma 4.1]{Park}.
His logarithmic mesh for the Farey expression is proportional
to \(n^{2/3}\). Here the changing Gaussian leads to a different mesh.

\begin{main}\label{sample}
Fix \(0<q\le4\pi\). The equivalence and both limits in
Theorems~\ref{main} and \ref{generalmain} remain valid when \(X\)
ranges only over
\[
 X_n=\exp(\sqrt{qn}),\qquad n=1,2,\ldots .
\]
In particular there are just \(\lfloor(\log Y)^2/q\rfloor\) test
points up to \(Y\). This counts scales, not the work at each scale.
\end{main}
\begin{proof}
Write \(u_n=\sqrt{qn}\). Use the combined multiplicities of
Lemma~\ref{singular} to define
\[
 f(u)=-\sum_\rho b_\rho G(\rho)^m\exp(\rho u+\rho^2/(2u)),
 \qquad \re u>0.
\]
It is real on the positive axis, with
\(\mathcal D(e^u)=f(u)+o(e^{u/2})\) there.
For \(u=x+iy,\ \rho=b+i\gamma\), completing a square in \(\gamma\)
gives
\begin{equation}\label{squarebound}
 \re\big(\rho u+\rho^2/(2u)\big)
 \le bx+\frac{xy^2}{2}+\frac{(y^2-b)^2}{2x}.
\end{equation}
Absolute summability gives local uniform convergence. In particular
\(|f(x+iy)|\ll e^{3x/2}\) for \(x\ge1,\ |y|\le1\).

For \(x_0=\sqrt{q(N+1/2)}>1\), consider
\begin{equation}\label{sampleerror}
 \sum_{n>N}\frac{q}{2u_n} f(u_n)e^{-zu_n}
 -\int_{x_0}^\infty f(x)e^{-zx}\dd x .
\end{equation}
Initially take \(\re z>3/2\). Integrate \(f(u)e^{-zu}\) times
\[
 K_q(u)=\frac{1}{1-\exp(-2\pi i u^2/q)}
\]
counterclockwise on the rectangle with real ends \(x_0\) and
\(x_1=\sqrt{q(M+1/2)}\), and imaginary ends \(-1,1\).
The integral equals the finite sum in \eqref{sampleerror} through
\(M\) by residues. On the bottom edge subtract \(1\) from the kernel.
The integral of the subtracted term can be moved to the real axis,
up to the two vertical end integrals. On the top edge
\(K_q=O_q(e^{-4\pi x/q})\), with the same bound for \(K_q-1\)
on the bottom. On the vertical sides the kernel stays bounded
as \(M\) grows. Indeed for \(|y|\le 1/x\) the phase is within
\(O_q(x^{-2})\) of an odd multiple of \(\pi\), and outside that
range the modulus of the exponential stays away from \(1\).
Thus the right ends vanish as \(M\to\infty\), while left ends
give entire functions of \(z\). The remaining two infinite
integrals are locally uniformly convergent in
\(\re z>3/2-4\pi/q\). Hence \eqref{sampleerror} continues
holomorphically to \(\re z>1/2\), including when \(q=4\pi\).

If the sampled lower bound holds, add \(C_0 e^{\sigma u_n}\)
to \(f(u_n)\) to make it nonnegative. Its weighted contribution
to the transform is holomorphic for \(\re z>\sigma\).
The weights \(q/(2u_n)\) are positive. The proof of
Lemma~\ref{singular} now applies to this discrete positive measure,
since \eqref{sampleerror} changes none of the singularities in
\(\re z>\sigma\). The converse and the growth exponent off the
line follow as before. On the line, the cosine series in
\eqref{profile} is uniformly continuous by absolute convergence.
The gaps \(u_{n+1}-u_n\) tend to zero, so it has the same lower
limit along the mesh. This also proves the sampled exponent on
the line.
\end{proof}

\paragraph{Recovering multiplicities on the line.}
Assume \(\beta=1/2\). Although the statistic is real, it recovers
the total multiplicity \(n_\tau\) at each absolute ordinate
\(\tau\ge0\). Put \(R(u)=e^{-u/2}\mathcal D(e^u)\). Then
\[
 \lim_{V\to\infty}\frac1V\int_1^V R(u)\cos(\tau u)\dd u
 =-\frac{n_\tau}{1+\one_{\{\tau>0\}}}\,G(1/2+i\tau)^m .
\]
Indeed the mean of two cosines is zero for different absolute
frequencies, one at the common frequency zero and $1/2$ at any
other common frequency. Absolute convergence in \eqref{profile}
justifies termwise averaging. In particular the ordinary mean reads
off the multiplicity of the central zero. For a complex character the
two signs of a nonzero ordinate are not distinguished.

The same formula holds on the mesh above if the integral is replaced
by \(\sum_{1\le u_n<V}(u_{n+1}-u_n)R(u_n)\cos(\tau u_n)\).
The continuous series times the cosine is uniformly continuous,
so the normalized quadrature error on a tail tends to zero with
the largest mesh width there. Fixed initial terms and the final
partial interval contribute \(o(1)\) after division by \(V\).
The \(o(1)\) error in \eqref{profile} also has vanishing average.

\section{Before Gaussian averaging in a real quadratic field}\label{hard}
In degree two one can already discard many outer factors in the
original window. The following estimate explains the exponent \(3/5\)
and does not assume class number one.

\begin{prop}\label{poisson}
For real quadratic \(K\), fixed unitary \(\chi\) and \(Y\ge1\),
\[
 U_\infty(Y)-R_{U,\infty}(Y)\ll Y^{-1/4}\log(2Y).
\]
Thus, for \(A_0=X^{3/5}/\log(2X)\), the contribution of
\(a\le A_0\) to the sum in \eqref{parity}, after subtracting
the corresponding residues, is \(O(\sqrt X/\log^{1/4}(2X))\).
\end{prop}
\begin{proof}
Choose integral ideals \(\mathfrak c\) prime to the conductor
\(\mathfrak f\), one for each inverse ideal class. Write
\(c=\NN\mathfrak c\). In the corresponding class
\(\bbI=(\alpha)\mathfrak c^{-1}\), \(\alpha\in\mathfrak c\setminus\{0\}\),
with \(b=|\alpha_1\alpha_2|/c\) in the two real embeddings.
On these generators \(\chi((\alpha))\) is a residue character
modulo \(\mathfrak f\), extended by zero, times
\[
 \prod_{\nu=1}^2\operatorname{sgn}(\alpha_\nu)^{e_\nu}
 |\alpha_\nu|^{i\theta_\nu}
\]
for appropriate signs and real exponents. Multiply by
\(\chi(\mathfrak c)^{-1}\). For a fundamental unit of absolute
first embedding \(e^L>1\), choose a smooth compactly supported
\(\psi\) with \(\sum_{j\in\ZZ}\psi(v+2jL)=1\) (normalize a bump
positive on a fundamental interval). Weight generators by
\(\psi(\log|\alpha_1/\alpha_2|)/2\). The denominator accounts
for the two roots of unity. This counts each ideal once even
when the individual character factors vary under a unit.

Split into cosets of \(\mathfrak f\mathfrak c\) in \(\mathfrak c\).
After scaling by \(R=\sqrt{cY}\), the remaining function of
\(x=\alpha_1/R,\ y=\alpha_2/R\) is, up to factors of modulus one,
\[
 f_Y(x,y)=\tfrac12\psi(\log|x/y|)\log(Y|xy|)g(\log|xy|)
 \operatorname{sgn}(x)^{e_1}\operatorname{sgn}(y)^{e_2}
 |x|^{i\theta_1}|y|^{i\theta_2}.
\]
It has fixed compact support away from the axes. It is continuous,
with possible jumps of normal derivative on the curved arcs
\(|xy|=e^{-h},1,e^h\). Its Fourier transform satisfies
\begin{equation}\label{decay}
 |\widehat f_Y(\nu)|\ll \log(2Y)(1+|\nu|)^{-5/2}.
\end{equation}
Indeed its distributional Laplacian is a piecewise smooth density
plus arc measures with smooth weights, all with fixed-order norms
\(O(\log(2Y))\) on the pieces. One integration by parts along
the frequency direction gives decay \(|\nu|^{-1}\) for the density,
including its boundary terms. On each arc the curvature is bounded
away from zero. Remove the portions where the tangential projection
of the unit frequency has size below \(|\nu|^{-1/2}\). Their length
is \(O(|\nu|^{-1/2})\). On the other portions split at the finitely
many turning points and integrate by parts to obtain the same bound.
Division by \(4\pi^2|\nu|^2\) gives \eqref{decay} for \(|\nu|\ge1\).

The Fourier series of the periodization converges absolutely.
Poisson summation on each coset bounds the nonzero frequencies
by \(O(R^2R^{-5/2}\log(2Y))\), since the dual lattice is fixed.
The zero frequencies together have the form
\(Y^{1+i(\theta_1+\theta_2)/2}(c_1\log Y+c_0)\)
for constants \(c_1,c_0\). To identify them without choices
of local normalizations, Mellin transform \(U_\infty(Y)\) with
measure \(Y^{-s}\dd Y/Y\). Its transform is \(-G(s)F'(s)\).
The integral below \(1\) is entire and the nonzero frequencies
above \(1\) are holomorphic for \(\re s>-1/4\).
Thus the zero frequencies are exactly the inverse pole term in
\eqref{polar}. Finally sum the absolute error over \(a\le A_0\),
using \(X^{-1/4}A_0^{5/4}\log(2X)\). This proves both claims.
\end{proof}

\section{A signed trace of two split primes}\label{pell}
This section gives a second way to see the prime sum in
\(\QQ(\sqrt2)\). The trace test uses the original window.
It is independent of the proof of the short-factor theorem.

Write \(\eps=1+\sqrt2,\ L=\log\eps,\ \tau=\pi/L,\ \lambda=\tau/2\).
Take
\[
 \xi((\alpha))=|\alpha/\bar\alpha|^{i\tau}.
\]
The ring \(\ZZ[\sqrt2]\) is norm Euclidean (round both coordinates),
and its units are \(\pm\eps^j\), as follows from the least unit
greater than \(1\). Hence the character is well defined. Its two
real exponents are opposite and nonzero, also for every positive power.
Fix \(0<h<(\log 3)/2\). For each odd split prime \(Xe^{-h}<p<Xe^h\),
choose a generator \(\alpha_p\) of one of the primes above \(p\)
such that
\[
 \alpha_p>0,\qquad r_p=\log(\alpha_p^2/p)\in(0,L).
\]
Here \(\alpha_p\) in a real expression denotes its first embedding.
Units translate the logarithm by \(2L\) and conjugation changes
its sign. An endpoint would give \(\alpha_p^2/p=1\) or \(\eps\),
impossible by valuations above \(p\). The same argument gives
distinct \(r_p\) for distinct primes. This choice fixes
\(\delta_p=N_{K/\QQ}(\alpha_p)/p=\pm1\).
For example, \(\alpha_7=3+\sqrt2\) would have logarithm above \(L\).
The folded choice is \(\eps(3-\sqrt2)=1+2\sqrt2\), of norm \(-7\).

\paragraph{Pairing rule.}
Put \(R=\lceil\sqrt X\rceil,\ w_p=\log p\,g(\log(p/X))\) and
\(m_p=\lfloor Rw_p\rfloor\). In increasing order of \(r_p\), list
\(m_p\) copies of each prime. Match the list to its reverse.
Let \(n_{pq}\) count occurrences of \(p\) opposite \(q\),
counting both directions. In a list with \(k>0\) nonempty blocks,
merging the breakpoints of the two orders gives
\[
 n_{pq}=n_{qp},\quad \sum_q n_{pq}=m_p,\qquad
 \#\{(p,q):n_{pq}>0\}\le2k-1 .
\]
Only a block containing the midpoint in its interior can meet itself.
An empty list gives an empty sum.

For a matched pair of distinct primes form
\begin{equation}\label{pellint}
 \gamma=\alpha_p\alpha_q=u+v\sqrt2,\quad
 \eps^{-1}\gamma^2=T+J\sqrt2,\quad z=T/(pq).
\end{equation}
The integer \(T\) is half the field trace in \eqref{pellint}.
Multiplication and the two real embeddings give
\begin{equation}\label{pellrel}
 T=2v^2-(u-2v)^2,\quad T^2+(pq)^2=2J^2,\quad
 z=\sinh(r_p+r_q-L).
\end{equation}
Indeed the two values of \(\eps^{-1}\gamma^2/(pq)\) are
\(e^{r_p+r_q-L}\) and \(-e^{L-r_p-r_q}\).
In particular \(|z|<\sinh L=1\). Both trigonometric arguments in the next formula lie between
\(-\pi/2\) and \(\pi/2\), so each summand has the sign of \(T\):
\begin{equation}\label{trace}
 D_{\rm tr}(X)=\frac1R\!
 \sum_{\substack{p\ne q\\|T|>X^{3/2}}}
 n_{pq}\cos(\lambda(r_p-r_q))
 \frac{\sin(\lambda\ars z)}{\lambda}.
\end{equation}

\begin{main}\label{prime}
For \(1/2\le\sigma<1\), \(D_{\rm tr}(X)\le O(X^\sigma)\)
for all sufficiently large real \(X\) if and only if
\(L_K(s,\xi)\) has no zero with \(\re s>\sigma\).
If, in addition, all positive powers of \(\xi\) have their
nontrivial zeros in \(\re s\le B\) for one fixed
\(1/2<B<9/10\), the same equivalence holds with the last
factor in \eqref{trace} replaced by
\(z(1-\kappa z^2)\), where \(\kappa=(1+\lambda^2)/6\).
\end{main}
\begin{proof}
The essential identity is
\[
 \frac{\cos(\tau r_p)+\cos(\tau r_q)}{2}
 =-\cos(\lambda(r_p-r_q))\sin(\lambda\ars z).
\]
Both marginals count the original list. Replacing \(m_p/R\) by
\(w_p\) costs \(O(\sqrt X/\log X)\), and a self-match costs
\(O_h(\log X)\). Pairs with \(|T|\le X^{3/2}\) cost
\(O_h(\sqrt X)\), since each normalized trace is \(O_h(X^{-1/2})\)
and \(\sum m_p/R=O_h(X)\). A split prime gives two conjugate
prime ideals. Prime powers of exponent at least two cost
\(O_h(\sqrt X)\) by Chebyshev's bound, as do inert primes of
norm \(p^2\). The ramified prime is harmless. Thus
\begin{equation}\label{PellP}
 P_\infty(X)=-2\lambda D_{\rm tr}(X)+O_h(\sqrt X)
 \qquad(\chi=\xi).
\end{equation}
The fixed-window formula after \eqref{EF} gives the forward
estimate from a zero-free region. Conversely, the lower bound
for \(P_\infty\) implies the same lower bound for
\(P_{\log X}(X)\) by positive averaging at \(Xe^v\), since
\(\int k_{\log X}(v)e^{\sigma v}\dd v=O(1)\). The bound extends
to small arguments by compact support. Apply Lemma~\ref{singular}.

For the polynomial version put
\(S_j=\sum_p w_p\cos(j\tau r_p)\). For \(j\ge1\) the same
fixed-window explicit formula gives
\[
 |S_j|\ll_h X^B\log(2+j).
\]
Indeed the conductor at finite places is fixed. The gamma factors
have shifts \(\pm ij\tau\), so the number of zeros in a unit height
interval at \(y\) is \(O(\log(2+j+|y|))\) by the completed
logarithmic derivative at \(2+iy\) and Stirling's formula.
On \(\re s=-1/2\) the functional equation gives the same logarithm
for the logarithmic derivative. The two trivial zeros on the
imaginary axis contribute \(O_h(1)\). The decay of \(G\) sums
these bounds uniformly.

For normalization only, the prime number theorem in the fixed
classes \(\pm1\bmod8\) gives
\(\sum w_p\sim h(e^h-1)X/2\).
Place half of each normalized block mass at each point
\(\pm r_p/(2L)\) on the circle. The Erdős--Turán inequality
\cite{ET}, truncated at \(\lfloor X\rfloor\), bounds its interval
discrepancy by
\[
 \ll_h X^{-1}+
 \sum_{1\le j\le X}\frac{X^{B-1}\log(2+j)+X^{-1/2}}j
 \ll_h E,\qquad E=X^{B-1}\log^2(2X).
\]
Apply this to symmetric intervals. If the list has length \(N\),
the entry at rank \(k'\) has \(r_p/L=(k'-1/2)/N+O_h(E)\),
by the distribution function on both sides of its jump.
Opposite ranks therefore give \(z=O_h(E)\).
The Taylor remainder after the cubic term in
\(\sin(\lambda\ars z)/\lambda\) is \(O(z^5)\).
Its total cost \(O_h(XE^5)\) is \(o(\sqrt X)\) since \(B<9/10\).
Also \(0<\kappa<1\), so no sign is changed.
\end{proof}

The bound stated in Liu \cite[Theorem 1.1]{Liu} would allow
\(B=0.848\) under the inputs specified there. Only the polynomial
approximation and estimates using its discrepancy bound need such
an input. A linear approximation alone costs \(O_h(XE^3)\), too
large for the critical scale at that value of \(B\).

\subsection*{Which signs can occur at a fixed absolute trace?}
The following restriction uses arithmetic beyond the two marginals.
Let \(\omega(n)\) count distinct rational prime factors and let
\(e(n)=(-1)^{\Omega_7(n)}\), counting factors \(7\bmod8\)
with multiplicity.
\begin{prop}\label{collisions}
For distinct split primes in the window, \(T\) is odd and coprime
to \(pq\). All prime divisors of \(|T|\) split, and
\[
 \operatorname{sgn} T=-\delta_p\delta_q e(pq|T|).
\]
For fixed \(t_0=|T|\), at most \(O_h(2^{\omega(t_0)})\)
unordered pairs occur, even without matching. If \(t_0>1\),
\(h<L/2\), and
\begin{equation}\label{nonres}
 \operatorname{dist}\big(\ars(X^2/t_0),L\ZZ\big)\ge 2h ,
\end{equation}
at most \(2^{\omega(t_0)-1}\) unordered pairs occur.
\end{prop}
\begin{proof}
Since \(|N_{K/\QQ}\gamma|=pq\), \(u\) is odd and \((u,v)=1\).
Thus \(T\) is odd. If \(p\mid T\), then \(p\mid J\) by
\eqref{pellrel}, so both primes above \(p\) divide \(\gamma^2\),
which is impossible. The same holds for \(q\).
The element \(\eta=(u-2v)+v\sqrt2\) is primitive with norm \(-T\).
No inert prime divides its norm. Also
\(T+\delta_p\delta_q pq=4v(u-v)\equiv0\bmod8\).
On positive integers supported on split primes, \(e\) is the character
modulo four. Applying that character proves the sign formula.

Each prime dividing \(t_0\) assigns its full exponent to one of two
prime ideals in \((\eta)\). There are at most \(2^{\omega(t_0)}\)
choices. The larger absolute embedding of \(\eta\) is
\(\asymp_h X\), since the map from \(\gamma\) to \(\eta\) is
invertible over the reals and both absolute embeddings of \(\gamma\)
are \(\asymp_h X\). For a given ideal, each choice of larger
embedding permits \(O_h(1)\) unit powers. Recovering \(\gamma\)
determines the unordered pair by its norm.

For the sharper assertion write \(\eta=x+y\sqrt2\) and put
\[
 A=\eps\eta^2/2,\quad B'=\eps^{-1}\bar\eta^2/2,\quad
 A-B'=x^2+4xy+2y^2=N_{K/\QQ}\gamma,\quad AB'=t_0^2/4 .
\]
The change \(\eta\mapsto\eps^{-1}\bar\eta\) interchanges \(A,B'\),
preserving \(pq\) and the conjugate pair of ideals.
Use it to orient each candidate so that \(A>B'\). This bookkeeping
operation need not give another folded pair. Now
\[
 s=\ars(pq/t_0),\quad A=t_0e^s/2,\quad B'=t_0e^{-s}/2,\quad
 |s-\ars(X^2/t_0)|<2h .
\]
The last inequality follows by differentiating \(\ars(e^v)\).
For equal oriented ideals the two \(s\)'s differ by \(2kL\) for
an integer \(k\), so \(4h<2L\) forces equality. For conjugate
oriented ideals their sum belongs to \(2L\ZZ\), contradicting
\eqref{nonres}. Primitivity and \(t_0>1\) make the conjugate
ideals distinct. This proves the bound.
\end{proof}

For a prime power \(t_0>1\) satisfying \eqref{nonres}, opposite
signs cannot occur together. Without that condition there is a
small counterexample. At \(X=647,\ h=\log(3/2)\), the pairs
\(\{449,631\}\) and \(\{937,953\}\) have traces \(-5081\) and
\(5081\), with directed multiplicities \(9\) and \(2\), respectively.

There is also a restriction imposed by the order. Along the list
\(x=r_p\) and \(y=L-r_q\) both increase weakly. Intervals with
endpoints \(x,y\) of opposite orientation have disjoint interiors.
For two such pairs let \(d\) be the gap between the intervals.
Then
\[
 |x_1-x_2|+|y_1-y_2|=|x_1-y_1|+|x_2-y_2|+2d .
\]
Indeed, in the order \(x_1\le y_1\le y_2\le x_2\) the gap
\(y_2-y_1\) is counted twice. Interchanging the coordinates covers
the other orientation.
Consequently a cancellation scheme confined to total endpoint
distance \(O(X^{-1/2})\) can touch only \(O_h(\sqrt X)\) total
absolute weight in \eqref{trace}. Indeed each participating
normalized trace is then \(O(X^{-1/2})\).
This observation limits local matching. It gives no lower bound
for the full signed sum.

\section{What remains to estimate}
For the character \(\xi\), equations \eqref{target} and \eqref{PellP}
give, with \(t=\log X\),
\[
 \mathcal D(X)=-2\lambda\int_{\RR} k_t(v)D_{\rm tr}(Xe^v)\dd v
                   +O_h(\sqrt X).
\]
The ranks, the weights and the trace cutoff here belong to the
scale \(Xe^v\); define the trace sum to be zero at bounded small
scales. This comparison is at square-root precision. The sharper
little-oh in \eqref{target} applies to the ideal sum, not to the
discarded terms in the trace model. In particular, proving a
lower bound of order \(-\sqrt X\) for \eqref{finite} remains
as hard as excluding every zero to the right of the critical line.
The factor of length \(O(\log^2 X)\) sits inside a sum whose outer
norm can reach \(DX\). A bound for the short factor taken in
isolation does not settle that question.

\paragraph{Preparation.}
The manuscript and supporting checks were developed with OpenAI
Codex under the direction of Zhongpai Gao. The finite checks test
identities and examples. They do not certify asymptotic estimates.

\clearpage\begingroup\raggedright
\endgroup
\end{document}